\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Distance from a Projection to Nilpotents of Bounded Index},
 pdfauthor={Yiheng Fang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\CC}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Kk}{\mathcal K}

\title{Distance from a Projection to Nilpotents of Bounded Index}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the operator norm distance from a projection of rank
$r\ge1$ in $M_n(\CC)$ to the matrices $N$ satisfying $N^k=0$, for
$4\le k\le n$. Let $a$ be the largest scalar at most $n/r$ such that
$aI$ is a sum of $k$ orthogonal projections on some nonzero complex
Hilbert space. The distance is $[2\cos(\pi/(2+a))]^{-1}$.
Each gap with left endpoint at least one gives a plateau in the
distance, with a strict drop at the right endpoint. We reduce
approximation to a scalar sum of positive contractions on $\CC^r$
by deforming a unitary product while preserving the spectra of its
generators. A determinant identity for consecutive gap endpoints
gives the block dimensions needed to attain the distance.
\end{abstract}



\section{Introduction}

For an orthogonal projection $P$ of rank $1\le r\le n$ define
\[
 d_k(P)=\min\{\|P-N\|:N\in M_n(\CC),\ N^k=0\},\qquad
 D(b)=\frac{1}{2\cos(\pi/(2+b))}\quad(b\ge1).
\]
We use the operator norm. The minimum exists since $N=0$ is feasible
and the feasible set with $\|P-N\|\le1$ is compact.

Every nilpotent in $M_n(\CC)$ has $n$th power zero. For this unrestricted
problem MacDonald~\cite{MacDonald} treated rank one and
Cramer~\cite{Cramer} treated rank $n-1$ and conjectured the general
formula. Izumi and Mori~\cite[Theorem~3]{IzumiMori} proved
$d_n(P)=D(n/r)$. For a fixed index bound Mori~\cite[Theorem~6]{Mori}
proved $d_k(P)\ge D(k)$. Since $D$ decreases strictly, we have
\begin{equation}\label{old}
 d_k(P)\ge\max\{D(k),D(n/r)\}=D(\min\{k,n/r\})\qquad(k\le n).
\end{equation}
For $kr\le n$, $r$ rank-one examples in dimension $k$ and a zero
block give equality. For $kr>n$, the inequality can be strict.

Let $\Sigma_k$ consist of all scalars $\alpha$ for which
$\sum_{j=1}^k Q_j=\alpha I$ on some nonzero complex Hilbert space,
possibly infinite dimensional. Here and below projections are
orthogonal projections. They may repeat or vanish, and their ranges
need not be pairwise orthogonal. The set $\Sigma_k\subset[0,k]$
contains every integer in this interval and is closed by
Lemma~\ref{closed}. Put
\[
 a_k(x)=\max(\Sigma_k\cap[0,x])\qquad(x\ge0).
\]
A gap is an interval $(u,v)$ disjoint from $\Sigma_k$ with both
endpoints in $\Sigma_k$ and $u<v$.

\begin{theorem}\label{main}
Let $4\le k\le n$ and let $P\in M_n(\CC)$ be a projection of rank
$r\ge1$. Then
\[
 \boxed{\displaystyle d_k(P)=D(a_k(n/r))
 =\frac{1}{2\cos\bigl(\pi/(2+a_k(n/r))\bigr)}.}
\]
Inequality~\eqref{old} is strict precisely when $n/r<k$ and
$n/r\notin\Sigma_k$. For every gap $(u,v)$ with $u\ge1$, both
endpoints are rational. The distance is $D(u)$ at all rational
ratios in $[u,v)$ and drops to $D(v)<D(u)$ at $v$.
\end{theorem}

Write $I_m$ for the identity, $\Tr$ for the unnormalized trace,
and $\le$ for the positive semidefinite order on Hermitian matrices.

\begin{theorem}[Approximation criterion]\label{crit}
Under the hypotheses of Theorem~\ref{main}, let $b\ge1$ be real.
Then $d_k(P)\le D(b)$ if and only if there exist $H_j\in M_r(\CC)$
such that
\begin{equation}\label{sum}
 0\le H_j\le I_r\quad(1\le j\le k),\qquad
 \sum_{j=1}^k H_j=bI_r,\qquad \sum_{j=1}^k\rk H_j\le n.
\end{equation}
\end{theorem}

Taking traces gives $rb\le\sum_j\rk H_j\le n$. At $b=n/r$ every
nonzero eigenvalue must equal one, so we need projections in the
specific dimension $r$. Inside a gap even the left endpoint may
fail this dimension test. For instance, $11/7$ lies in the gap
$(3/2,8/5)$ of $\Sigma_4$, yet $(3/2)I_7$ has nonintegral trace.

Sections~\ref{flags}--\ref{deform} prove Theorem~\ref{crit} via
flags and unitary products. Section~\ref{bound} bounds $b$ by
varying the range projections.
Kruglyak, Rabanovich, and Samoilenko classified scalar sums on
Hilbert spaces~\cite{KRS} and their possible finite dimensions
\cite{KRSfinite}. Sections~\ref{gaps} and~\ref{attain} give a direct
construction in dimension $r$ using the two gap endpoints.

\section{Flags and positive increments}\label{flags}

We adapt the flag argument of Izumi and Mori~\cite[Lemmas~4--8]{IzumiMori}
to a prescribed number of steps.

\begin{lemma}\label{flag}
For $d>0$, $d_k(P)\le d$ if and only if there are matrices in
$M_r(\CC)$ satisfying
\begin{equation}\label{chain}
 \begin{aligned}
 &0=A_0\le\cdots\le A_k=I_r,\qquad
   \sum_j\rk(A_j-A_{j-1})\le n,\\
 &\|(I-A_{j-1})^{1/2}A_j^{1/2}\|\le d\quad(1\le j\le k).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
A matrix satisfies $N^k=0$ precisely when it lowers a flag of
projections $0=F_0\le\cdots\le F_k=I_n$, meaning
$NF_j\CC^n\subseteq F_{j-1}\CC^n$. Take the projections onto
$\ker N^j$ in one direction and iterate the inclusions in the other.
For a fixed flag the condition for such an $N$ with error at most $d$ is
\begin{equation}\label{corner}
 \|(I-F_{j-1})PF_j\|\le d\quad(1\le j\le k).
\end{equation}
Necessity follows by subtracting $N$. We prove sufficiency by a
finite completion argument in the spirit of Arveson~\cite{Arveson}.

Put $X=P/d$, $E_j=F_j-F_{j-1}$. Construct a contraction $T$ with
$E_jTF_j=E_jXF_j$ in descending row order. Suppose the later rows
form a contraction $R$ into $(I-F_j)\CC^n$, initially zero.
Then $RF_j=(I-F_j)XF_j$ by the prescribed values. For $h\in F_j\CC^n$,
\eqref{corner} gives
\[
 \|E_jXh\|^2\le\|h\|^2-\|Rh\|^2=\|Lh\|^2,\qquad L=(I-R^*R)^{1/2}.
\]
Thus $Lh\mapsto E_jXh$ defines a contraction on $L(F_j\CC^n)$.
Extend it by zero on the orthogonal complement to a contraction
$B$ into $E_j\CC^n$. Stacking $BL$ with $R$ preserves contractivity
since $L^2+R^*R=I$. At completion $N=P-dT$ lowers the flag.

Write $P=VV^*$ with $V:\CC^r\to\CC^n$ isometric. For $A_j=V^*F_jV$
the increments $V^*E_jV$ have ranks at most $\rk E_j$. With
$Y=(I-F_{j-1})V$, $Z=F_jV$, polar decomposition gives
\[
 \|YZ^*\|=\|(Y^*Y)^{1/2}(Z^*Z)^{1/2}\|
         =\|(I-A_{j-1})^{1/2}A_j^{1/2}\|.
\]
This converts \eqref{corner} into the norm bounds in \eqref{chain}.

Conversely, split $\CC^n$ into orthogonal summands of dimensions at
least $\rk\Delta_j$, where $\Delta_j=A_j-A_{j-1}$, putting any
excess in the last summand. Follow $\Delta_j^{1/2}$ by an isometry
of its range into summand $j$. Stacking these maps gives an isometry
$W$ since $\sum_j\Delta_j=I_r$. For the projection $G_j$ onto the
first $j$ summands, $W^*G_jW=A_j$. Extend $Vh\mapsto Wh$ to a
unitary $U$ on $\CC^n$. Then $F_j=U^*G_jU$ satisfies \eqref{corner}.
\end{proof}

\section{From chains to unitary products}

For a unitary $V$ whose spectrum $\sigma(V)$ omits $1$, set
$C(V)=\ii(V+I)(V-I)^{-1}$. Its eigenvalue corresponding to
$e^{\ii\psi}$, $0<\psi<2\pi$, is $\cot(\psi/2)$.

\begin{lemma}\label{angles}
Let $U$ be a continuous piecewise $C^1$ unitary matrix path on a
compact interval with $K=-\ii U^*U'\ge0$ on each smooth piece.
Its eigenvalues counted with multiplicity admit continuous
nondecreasing real angles $\phi_\ell$ with any prescribed initial
lifts. On each subinterval the sum of their changes is
$\int\Tr K(s)\,ds$ over that subinterval.
\end{lemma}

\begin{proof}
Locally choose a constant $\eta$ so $V=e^{-\ii\eta}U$ avoids $1$.
Using $V'=\ii VK$ and $M^{-*}=(M^{-1})^*$ gives
\begin{equation}\label{der}
 C(V)'=-2(V-I)^{-*}K(V-I)^{-1}.
\end{equation}
The ordered eigenvalues of $C(V)$ are nonincreasing by min--max.
Applying $x\mapsto2\operatorname{arccot}(x)+\eta$, with inverse
cotangent in $(0,\pi)$, gives continuous nondecreasing angles.
Take a finite subdivision admitting such choices. At joins match
equal eigenvalues with multiplicity and shift each new angle by a
multiple of $2\pi$ to agree with its previous lift. This also allows
the prescribed initial lifts. Since $\det U=\exp(\ii\sum_\ell\phi_\ell)$
has logarithmic derivative $\ii\Tr K$, integration and continuity
give the assertion for real increments.
\end{proof}

For $0\le H_j\le I_m$, $t>0$, follow the ordered product by
concatenating $(\prod_{\ell<j}e^{\ii tH_\ell})e^{\ii stH_j}$,
$0\le s\le1$, in increasing order of $j$. The generator on piece
$j$ is $tH_j$.

\begin{corollary}\label{turn}
Suppose
\begin{equation}\label{prod}
 \prod_{j=1}^k e^{\ii tH_j}=e^{\ii tb}I_m,\qquad
 \sum_j\Tr H_j=mb,\qquad 0<tb<2\pi.
\end{equation}
The nondecreasing angles starting at zero stay in $[0,tb]$.
On every common reducing subspace $E$ of the $H_j$,
$\sum_j\Tr(H_j|_E)=b\dim E$.
\end{corollary}

\begin{proof}
The final angles are $tb+2\pi h_\ell$ with integers $h_\ell\ge0$.
Their sum is $mtb$ by Lemma~\ref{angles}, so all $h_\ell$ vanish.
Applying the lemma separately on $E$ and $E^\perp$ gives the same
lower bound $tb$ for each final angle. The two sums still total
$mtb$, forcing equality on both summands.
\end{proof}

Fix $b\ge1$ and put
\[
 t=\frac{2\pi}{2+b},\qquad c=\cot(t/2),\qquad z=e^{\ii t},
 \qquad d=D(b).
\]
Then $0<t\le2\pi/3$, $tb=2\pi-2t$, and $d>1/2$. For $0\le A\le I$ set
\[
 C_A=c(I-2A),\qquad U_A=(C_A+\ii I)(C_A-\ii I)^{-1}.
\]
Since $C(U_A)=C_A$, the map $A\mapsto U_A$ is a bijection onto
unitaries with angles in $[t,2\pi-t]$. We have $U_0=zI$, $U_I=z^{-1}I$. By \eqref{der}, $A'\ge0$ along a
smooth path is equivalent to $-\ii U_A^*U_A'\ge0$.

For positive contractions $A,B$ write $S_A(B)=(I-A)^{1/2}B(I-A)^{1/2}$.
We claim
\begin{equation}\label{step}
 \begin{aligned}
 \rk(U_A^*U_B-I)&=\rk(B-A),\\
 z\in\sigma(U_A^*U_B)&\iff d^2\in\sigma(S_A(B)).
 \end{aligned}
\end{equation}
The first identity follows by differencing $U_A=I+2\ii(C_A-\ii I)^{-1}$
and its counterpart for $B$ using the inverse difference formula.
For the second, put $C=C_A$, $E=C_B$. In the indicated factor order,
\begin{align*}
 (E-\ii I)(U_B-zU_A)(C-\ii I)
 &=(1-z)(EC+I)+\ii(1+z)(C-E)\\
 &=(1-z)\big((E-cI)(C+cI)+(1+c^2)I\big)\\
 &=(1-z)(1+c^2)\big(I-d^{-2}B(I-A)\big).
\end{align*}
Here $\ii(1+z)/(1-z)=-c$ and $4c^2/(1+c^2)=d^{-2}$.
The outer factors on the left are invertible. Applying
$\det(I-XY)=\det(I-YX)$ on the right proves the claim even for
singular $I-A$.

\begin{proposition}\label{product}
With these parameters, \eqref{chain} holds if and only if there are
positive contractions $H_j$ satisfying \eqref{prod} in dimension
$m=r$ with $\sum_j\rk H_j\le n$.
\end{proposition}

\begin{proof}
Given \eqref{chain}, consider one step $A=A_{j-1}$, $B=A_j$.
For $B_s=(1-s)A+sB$ the relative path $U_A^*U_{B_s}$ starts at $I$
and has positive semidefinite generator. Since $A(I-A)\le I/4$
and $\|S_A(B)\|=\|(I-A)^{1/2}B^{1/2}\|^2$, we have
\[
 S_A(B_s)\le((1-s)/4+sd^2)I<d^2I\qquad(0\le s<1).
\]
By \eqref{step} the path avoids $z$ before the endpoint.
Its nondecreasing angles from zero thus stay in $[0,t]$ through
the endpoint. Dividing the final angles by $t$ in a spectral
decomposition gives $0\le H_j\le I$ with $e^{\ii tH_j}=U_A^*U_B$
and $\rk H_j=\rk(B-A)$ by \eqref{step}.

The product telescopes to $z^{-2}I=e^{\ii tb}I$. Concatenating the
paths $U_{B_s}$ gives angles in $[t,2\pi-t]$ with branch cut at $1$.
They all start at $t$ and end at $2\pi-t$. Left multiplication by
$U_A^*$ on each piece preserves its generator, so Lemma~\ref{angles}
identifies the total change $r(2\pi-2t)$ with $t\sum_j\Tr H_j$.

Conversely, multiply the product path by $z$. Corollary~\ref{turn}
puts its angles in $[t,t+tb]=[t,2\pi-t]$. Inverting the transform
gives a piecewise smooth path of contractions from $0$ to $I$,
increasing by \eqref{der}. Take its values at the joins and endpoints
for the chain. On step $j$ starting at $A$, let $B_s$ denote the
current contraction. Then $U_A^*U_{B_s}=e^{\ii stH_j}$ avoids $z$
for $s<1$. By \eqref{step}, $\|S_A(B_s)\|$ starts at most $1/4<d^2$
and cannot equal $d^2$ before the endpoint. Continuity gives the
bound there. Also $\rk(B_1-A)=\rk H_j$ since $t<2\pi$.
\end{proof}

\section{Deformation with prescribed spectra}\label{deform}

\begin{lemma}\label{def}
Fix $m,k\ge1$, $b>0$, $0<T<2\pi$ with $Tb<2\pi$. Prescribe
$k$ lists of $m$ eigenvalues in $[0,1]$ with combined sum $mb$.
Call $s\in[0,T]$ feasible if Hermitian matrices $H_j$ with the
respective lists satisfy
\begin{equation}\label{family}
 \begin{cases}
  \sum_j H_j=bI_m,&s=0,\\
  \prod_j e^{\ii sH_j}=e^{\ii sb}I_m,&s>0.
 \end{cases}
\end{equation}
If one parameter is feasible, every parameter is feasible.
\end{lemma}

\begin{proof}
Induct on $m$. For $m=1$ the trace assumption gives both equations.
Compactness of the product of the prescribed unitary orbits gives
closedness of the feasible set away from zero. At zero use
\[
 e^{-\ii sb}\prod_j e^{\ii sH_j}
 =I+\ii s\Big(\sum_j H_j-bI\Big)+O(s^2)
\]
uniformly on those orbits. A converging subsequence of solutions
as $s\downarrow0$ therefore yields the additive equation.

Fix a solution at $s_0$. If the $H_j$ have a common nonzero proper
reducing subspace, split the lists according to this subspace and
its orthogonal complement. Each combined trace equals $b$ times
the corresponding dimension by the sum equation at zero or by
Corollary~\ref{turn} with $t=s_0$ otherwise. Induction on each
summand and direct sums give feasibility everywhere.

At an irreducible solution we prove relative openness. For
skew-Hermitian $X_j$ put $H_j(X_j)=e^{X_j}H_je^{-X_j}$ and
$X=(X_1,\ldots,X_k)$. Near $(s_0,0)$ set
\[
 W(s,X)=e^{-\ii sb}\prod_j e^{\ii sH_j(X_j)},\qquad
 F(s,X)=\frac{1}{\ii s}\log W(s,X)
\]
using the logarithm vanishing at $I$. If $s_0=0$, the analytic
logarithm vanishes identically at $s=0$, so division gives an
analytic extension $F(0,X)=\sum_j H_j(X_j)-bI$ by the expansion
above. For real parameters $F$ is traceless Hermitian. Indeed $W$
is unitary of determinant one, so $\Tr\log W\in2\pi\ii\mathbb Z$
is locally zero by continuity. Locally $F=0$ is exactly
\eqref{family} for the conjugated tuple.

Let a traceless Hermitian $Y$ be orthogonal to the image of
$D_XF(s_0,0)$ under the real inner product $\Tr(YZ)$.
At $s_0=0$ the derivative is $\sum_j[X_j,H_j]$.
Testing one variable at a time gives $\Tr([H_j,Y]X_j)=0$.
Taking $X_j=[H_j,Y]^*$ yields $[H_j,Y]=0$.

For $s_0>0$ put $V_j=e^{\ii s_0H_j}$, $L_0=I$, $L_j=V_1\cdots V_j$.
Differentiating each factor gives $[X_j,V_j]$. Since
$L_k=e^{\ii s_0b}I$ and the derivative of $\log$ at $I$ is the identity,
\[
 D_XF(s_0,0)[X]=\frac{1}{\ii s_0}
 \sum_j L_{j-1}(X_j-V_jX_jV_j^*)L_{j-1}^*.
\]
Writing $Y_j=L_{j-1}^*YL_{j-1}$ and testing $X_j=\ii Z$ for
arbitrary Hermitian $Z$ gives $Y_j=V_j^*Y_jV_j$. First $Y_1=Y$
commutes with $V_1$. Whenever $Y$ commutes with the preceding
factors, $Y_j=Y$, so $Y$ commutes with $V_j$ as well.
Injectivity of $x\mapsto e^{\ii s_0x}$ on $[0,1]$ now gives
$[Y,H_j]=0$ for every $j$.

In both cases the eigenspaces of $Y$ reduce all $H_j$, so $Y$ is
scalar and thus zero. The derivative is onto the traceless Hermitian
matrices. Restrict $X$ to a linear complement of its kernel and apply
the real implicit function theorem to solve $F=0$ for nearby $s$.
The feasible set is therefore relatively open and closed, completing
the induction by connectedness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{crit}]
Lemma~\ref{flag} and Proposition~\ref{product} reduce the distance
bound to \eqref{prod} with $m=r$ and $\sum_j\rk H_j\le n$.
Take $T=t=2\pi/(2+b)$ in Lemma~\ref{def}. We have $tb=2\pi-2t<2\pi$,
and the additive equation implies the trace constraint.
Prescribing the lists preserves all ranks, so feasibility at $t$
is equivalent to \eqref{sum}.
\end{proof}

\section{The obstruction from projection sums}\label{bound}

\begin{lemma}\label{closed}
The set $\Sigma_k$ is compact.
\end{lemma}

\begin{proof}
Let $\alpha_\ell\in\Sigma_k$ tend to $\alpha$ with realizing
tuples $Q_{\cdot,\ell}$ and choose a unit vector $\xi_\ell$ in
each space. For all words $w$ in $k$ letters, including the empty
word, form $w(Q_{\cdot,\ell})\xi_\ell$. Their pairwise inner products
are bounded by one in modulus and have simultaneous limits along a
diagonal subsequence. The limiting Gram form on formal linear
combinations of words is positive semidefinite. Quotient by its null
space and complete. The empty word has norm one.

Prepending letter $j$ induces a contraction since the norm inequality
holds on finite combinations before taking limits. Self-adjointness
and idempotence pass to the limit by the same inner product identities.
The sum acts as $\alpha I$ on every word since the error there was
at most $|\alpha_\ell-\alpha|$. Density gives $\alpha\in\Sigma_k$.
\end{proof}

\begin{lemma}\label{ob}
If projections $R_j$ on $\CC^r$ satisfy $\sum_jR_j\ge bI_r$ and
$\sum_j\rk R_j\le n$, then $b\le a_k(n/r)$. In particular this
bound holds in \eqref{sum}.
\end{lemma}

\begin{proof}
For $\tau>0$ minimize $\Tr e^{-\tau S}$, $S=\sum_jQ_j$, over the
compact set of projection tuples with $\rk Q_j=\rk R_j$.
At a minimizer conjugate $Q_j$ by $e^{sX}$ for skew-Hermitian $X$.
Differentiating the exponential series under the trace and cycling
the factors gives
\[
 0=-\tau\Tr(e^{-\tau S}[X,Q_j])
   =-\tau\Tr([Q_j,e^{-\tau S}]X).
\]
Choose $X$ equal to the adjoint of the skew-Hermitian commutator.
Thus the commutator vanishes. Injectivity of the real exponential
implies each $Q_j$ commutes with $S$. Its minimum eigenspace
therefore reduces all $Q_j$, so restriction gives
$\lambda=\lambda_{\min}(S)\in\Sigma_k$. Moreover
\[
 \lambda\le\Tr S/r\le n/r,\qquad
 e^{-\tau\lambda}\le\Tr e^{-\tau S}
 \le\Tr\exp\Big(-\tau\sum_jR_j\Big)\le r e^{-\tau b}.
\]
Hence $a_k(n/r)\ge b-(\log r)/\tau$ for every $\tau>0$.
Let $\tau\to\infty$. For \eqref{sum} use the range projections
$R_j$ of $H_j$, which dominate $H_j$ and have the same ranks.
\end{proof}

\section{Gap endpoints and their dimensions}\label{gaps}

Call a reduced fraction $p/q$, $q>0$, \emph{realized} if $k$
projections on $\CC^q$ sum to $(p/q)I_q$. This is the least possible
finite dimension since $mp/q$ must be integral in dimension $m$.

\begin{lemma}\label{gap}
For $k\ge4$ every rational $x\in[0,k]$ is realized or belongs to
a gap $(u,v)$ of $\Sigma_k$ with realized endpoints satisfying
\begin{equation}\label{det}
 u=p/q,\qquad v=p'/q',\qquad p'q-pq'=1.
\end{equation}
In particular every rational member of $\Sigma_k$ is realized,
and every gap has endpoints of this form.
\end{lemma}

\begin{proof}
We record the dimension changes under two symmetries of the scalar
sum problem~\cite{KRS,KRSfinite}. Complementing each projection
takes $x$ to $k-x$ in the same dimension. For $x>1$ we also have
\[
 f(x)=\frac{x}{x-1},\qquad x\in\Sigma_k\iff f(x)\in\Sigma_k.
\]
Indeed, given $\sum_j Q_j=xI$ on $\Hh$, set $\Kk=\bigoplus_jQ_j\Hh$
with coordinate embeddings $J_j$. The sum map $L:\Kk\to\Hh$,
$L((\xi_j)_j)=\sum_j\xi_j$, satisfies $LL^*=xI$. The projection
$E=I-x^{-1}L^*L$ onto $\ker L$ satisfies $J_j^*EJ_j=(1-1/x)I$.
Thus $W_j=(1-1/x)^{-1/2}EJ_j$ are isometries into $\ker L$, which
is nonzero since some $Q_j\ne0$. As $\sum_jJ_jJ_j^*=I_{\Kk}$,
\[
 \sum_j W_jW_j^*=(1-1/x)^{-1}I_{\ker L}=f(x)I_{\ker L}.
\]
Applying the involution again gives the converse. If $\dim\Hh=m$
is finite, $\dim\Kk=xm$ by trace and $\dim\ker L=(x-1)m$ by
surjectivity.

On numerator and denominator columns these maps act respectively by
\[
 \binom pq\mapsto\binom{kq-p}q,\qquad
 \binom pq\mapsto\binom p{p-q}.
\]
Both integer matrices have determinant $-1$, preserving coprimality
and the absolute determinant of pairs. The new denominators agree
with the dimensions just computed, so realization is preserved.
Both maps decrease and are involutions on their domains. They
therefore take gaps whose closed intervals lie in the domain to
gaps with reversed endpoints, preserving \eqref{det}. This exclusion
of interior points applies also to infinite-dimensional sums.

\smallskip
\noindent\emph{The middle interval.}
Integers are realized using identities and zeros. For nonintegral
$x=p/q\in[2,k-2]$ we use the spectral tetris construction
\cite{Tetris}. We form unit vectors in $\CC^q$ whose outer products
sum to $xI_q$, filling coordinates in order. At coordinate $\ell$
let $w$ be $x$ less the contribution from the preceding step.
Insert $\lfloor w\rfloor$ copies of $e_\ell$ in the standard basis.
If $h=w-\lfloor w\rfloor>0$, insert both vectors
\[
 \sqrt{h/2}\,e_\ell\ \pm\sqrt{1-h/2}\,e_{\ell+1}.
\]
Their outer products together contribute $h$ and $2-h$ on the two
coordinates and zero off the diagonal. Since $2-h<2\le x$, each
remaining amount is nonnegative. At coordinate $q$ the amount left
is $p$ minus the number of vectors inserted, by trace, since all
earlier coordinates are full. Thus no pair extends past $q$.

At most $\lfloor x\rfloor+3\le k$ vectors meet any coordinate.
Without an incoming pair there are at most $\lfloor x\rfloor$
singletons and two outgoing vectors. An incoming pair contributes
more than one, leaving at most $\lfloor x\rfloor-1$ singletons
in addition to the two pairs. In order of leftmost
support coordinate, give each vector a color unused by earlier
vectors with intersecting support, breaking ties arbitrarily. Every earlier support
intersecting the current support contains its left endpoint, since
supports are intervals. Hence at most $k-1$ colors are forbidden.
Within each color the vectors have disjoint supports and are
orthonormal. Their outer products sum to one projection, zero for
an unused color, giving the required $k$ projections.

\smallskip
\noindent\emph{Induction on $q$.}
The case $q=1$ and the middle interval are settled. For $x>k-2$
first use $k-x<2$ at the same denominator and transfer the answer
back. It suffices to handle $0<x<2$.
The interval $(0,1)$ is a gap since any sum containing a nonzero
projection has norm at least one. Also $(1,k/(k-1))$ is a gap
since $f$ sends its interior above $k$. The endpoint $k/(k-1)=f(k)$
is realized, and both pairs satisfy \eqref{det}.

For $k/(k-1)\le x=p/q<2$ we have
\[
 y=f(x)=p/(p-q)\in(2,k],\qquad 0<p-q<q.
\]
Apply induction to this reduced fraction. If $y$ is realized,
so is $x=f(y)$. Otherwise the lower endpoint of its gap is at
least $2$ since $2\in\Sigma_k$. Thus $f$ applies to the whole
closed interval and gives the desired gap for $x$. This completes
the induction. Every gap contains a rational point, and the gap
containing that point is unique.
\end{proof}

\section{Attainment and plateaus}\label{attain}

\begin{proof}[Proof of Theorem~\ref{main}]
Set $x=n/r$, $a=a_k(x)\ge1$. We verify \eqref{sum} for $b=a$
on $\CC^r$. If $x\ge k$, then $a=k$ and $k$ identities have total
rank $kr\le n$. If $x<k$ belongs to $\Sigma_k$, write $x=p/q$ in
lowest terms. Lemma~\ref{gap} gives projections in dimension $q$.
Since $q\mid r$, taking $r/q$ copies in direct sum gives sum $xI_r$
and total rank $rx=n$.

Otherwise $x$ lies in a gap $(u,v)$ as in \eqref{det}, with $a=u$.
Put
\[
 M=p'r-q'n,\qquad M'=qn-pr.
\]
These integers are positive since $u<x<v$. Substitution gives
\begin{equation}\label{blocks}
 M\binom pq+M'\binom{p'}{q'}=(p'q-pq')\binom nr=\binom nr.
\end{equation}
Choose projection tuples $(Q_j)$ and $(Q'_j)$ realizing $u$ and
$v$ in dimensions $q$ and $q'$. Define
\[
 H_j=Q_j^{\oplus M}\oplus\left(\frac uv Q'_j\right)^{\oplus M'}.
\]
By \eqref{blocks} the dimension is $Mq+M'q'=r$. Since $0<u/v<1$,
these are positive contractions. Scaling changes each $vI_{q'}$
to $uI_{q'}$ without changing ranks. By trace the two projection
tuples have total ranks $p$ and $p'$, respectively. Thus
\[
 \sum_j H_j=uI_r,\qquad \sum_j\rk H_j=Mp+M'p'=n,
\]
even when $q$ does not divide $r$.

Theorem~\ref{crit} gives $d_k(P)\le D(a)$. For every $b>a$,
Lemma~\ref{ob} excludes \eqref{sum}, so $d_k(P)>D(b)$. Letting
$b\downarrow a$ proves equality by continuity. Since $D$ decreases
strictly, \eqref{old} is strict exactly when $a<\min\{k,x\}$,
equivalently $x<k$ and $x\notin\Sigma_k$.

For any gap with $u\ge1$, $a_k$ equals $u$ on $[u,v)$ and $v$ at
$v$. Both endpoints are rational by Lemma~\ref{gap}. Every rational
ratio at least one occurs with $n\ge k$ by scaling numerator and
denominator together. Thus the plateau and the strict drop both
occur for finite matrices.
\end{proof}

\subsection*{Examples}
The gap $(1,k/(k-1))$ gives $d_k(P)=1$ for $r>(1-1/k)n$,
with a strict decrease at equality. For $k=4$, the map
$y\mapsto f(4-y)$ sends $(1,4/3)$ to $(3/2,8/5)$.
At $(n,r)=(11,7)$, \eqref{blocks} reads $(11,7)=(3,2)+(8,5)$.
Scaling the five-dimensional block by $15/16$ gives sum $(3/2)I_7$
and total rank $3+8=11$. At the right endpoint the five-dimensional
tuple alone suffices without scaling. Thus
\[
 d_4(P)=
 \begin{cases}
 \bigl[2\cos(2\pi/7)\bigr]^{-1}, &(n,r)=(11,7),\\
 \bigl[2\cos(5\pi/18)\bigr]^{-1}, &(n,r)=(8,5).
 \end{cases}
\]
The first value exceeds both $D(11/7)$ and $D(4)$.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}